\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=28mm,right=28mm,top=25.5mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage{fancyhdr,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Factor complexity of rounded sequences with inverse-square curvature},pdfauthor={Luca Pezzullo},pdfkeywords={Factor complexity, Diophantine approximation, affine lattices, first occurrences, Fibonacci numbers}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\ph}{\varphi}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\nn}[1]{\lVert #1\rVert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\LL}{\mathcal L}
\newcommand{\CC}{\mathfrak C}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\ASL}{\mathrm{ASL}_2}
\newcommand{\calR}{\mathcal R}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{empty}
\begin{center}
{\LARGE\bfseries Factor complexity of rounded sequences\\[3pt]
with inverse-square curvature\par}
\vspace{10pt}
{\large Luca Pezzullo\par}
\vspace{4pt}
University of Padova, Italy\\
\href{mailto:luca.pezzullo@unipd.it}{luca.pezzullo@unipd.it}\\[3pt]
January 1, 2027
\end{center}

\noindent\textit{Preface on the use of AI.}
This work was developed with extensive use of OpenAI ChatGPT. The AI system contributed to the mathematical constructions, discovery and internal checking of the proofs, literature searches, design and execution of computational checks, and drafting, translation and revision of the manuscript.

\begin{abstract}
Suppose $x$ is $C^2$, $x'(r)\to c$ for an irrational $c\in(0,1)$, and $r^2x''(r)\to-\beta\ne0$. Let $P(L)$ count distinct length-$L$ factors of the first differences of $\lfloor x(n)\rfloor$. We prove that $P(L)/L^{3/2}$ converges if and only if $q^2\|qc\|\to\infty$, where $\|\cdot\|$ denotes distance to the nearest integer. The limit is $\sqrt{|\beta|}$ times a universal positive constant. The same criterion governs the uniform convergence of cumulative first-occurrence counts on this scale and holds for a class of perturbed inverse thresholds. We represent repeated factors by sign comparisons on affine lattices. Ratner's theorem identifies the limiting measure in the nonresonant case. At the critical Diophantine scale the limiting lattices have a vertical period. The limiting count as a function of the length parameter has a jump in its second derivative at every positive integer. We give an exact quadratic formula for the column probabilities at small curvature. The linear coefficient counts normalized finite Sturmian words and determines the jumps through Euler's totient function. We also obtain two-sided bounds in terms of rational approximation and apply the results to the exact one-axis delay sequence in K3 and LP.
\end{abstract}



\section{Introduction and results}\label{intro}
For irrational $c\in(0,1)$ the first differences of $\fl{cn+\xi}$ form a Sturmian word with $L+1$ factors of length $L$. What happens if the intercept drifts logarithmically? Consider
\[
 u_n=\fl{cn+\beta\log n+\xi},\qquad d_n=u_{n+1}-u_n,\qquad \beta\ne0.
\]
At every fixed length the recurrent language is still Sturmian. Yet words occurring only finitely often can account for almost all distinct factors at large lengths. We determine when their total number has an asymptotic equivalent on the scale $L^{3/2}$.

\subsection{The class of sequences}
Fix $c\in(0,1)\setminus\mathbb Q$. All indices start at fixed positive integers. Let $f$ be $C^2$ on a real half-line with $f'(t)\to1/c$, and write $x=f^{-1}$ there. At integer arguments suppose that for a fixed positive integer $h_0$,
\begin{equation}\label{error}
 A(t)=f(t)+E_t,\qquad E_t=O(t^{-1}),\qquad E_{t+h_0}-E_t=O(t^{-2}).
\end{equation}
For $n\ge n_0$ define
\begin{equation}\label{floor}
 \ell_n=\min\{t\in\Z:t\ge t_0,\ A(t)>n\},\qquad
 u_n=\ell_n-1,\qquad d_n=u_{n+1}-u_n.
\end{equation}
The strict test gives $u_n=\fl{x(n)}$ eventually when $E=0$. Thus one can start with a smooth phase $x$ and take $f$ to be its inverse. Any finite changes at the beginning affect at most $O(1)$ factors of each length. Our principal curvature assumption is
\begin{equation}\label{curv}
             \lim_{r\to\infty} r^2x''(r)=-\beta,\qquad 0<|\beta|<\infty ,
\end{equation}
where $r$ is real. Put $b=|\beta|$, $H=L^{3/2}$, $w_{n,L}=d_n\cdots d_{n+L-1}$ and
\[
 \LL_L=\{w_{n,L}:n\ge n_0\},\quad P(L)=|\LL_L|,\quad
 V_L(u)=H^{-1}\#\{w_{n,L}:n_0\le n\le uH\}.
\]
Thus $V_L(\infty)=P(L)/H$. Write $\LL_L^0$ for the language with $E=0$ and $\nn{t}=\min_{p\in\Z}|t-p|$.

\begin{theorem}[Convergence criterion]\label{main}
Assume \eqref{error}--\eqref{curv}. The following are equivalent.
\begin{enumerate}
\item[(i)] $q^2\nn{qc}\to\infty$ as $q\to\infty$ through the positive integers.
\item[(ii)] $P(L)/L^{3/2}$ converges.
\item[(iii)] $V_L$ converges uniformly on $[0,\infty]$.
\end{enumerate}
Under these conditions,
\begin{align}
 V_L(u)&\longrightarrow V_b(u)=\int_0^u p(b/v^2)\dd v,\label{vlimit}\\
 P(L)&\sim\sqrt b\,\CC L^{3/2},\qquad
 \CC=\int_0^\infty p(1/v^2)\dd v,\qquad
 |\LL_L\triangle\LL_L^0|=o(L^{3/2}).\label{asymp}
\end{align}
The continuous function $p$ defined in \eqref{density} is universal and satisfies, for $k>0$,
\begin{equation}\label{est}
 \max\left\{\frac{k}{2k+2304},\,1-6(4/k)^{1/3}\right\}
 \le p(k)\le\min\{1,k/6\}.
\end{equation}
In particular $\pi/(96\sqrt2)\le\CC\le\sqrt{2/3}$. For every irrational $c$, the conclusions \eqref{vlimit}--\eqref{asymp} hold along $L=\fl{Q^{3/2}}$ as $Q$ runs through the convergent denominators of $c$.
\end{theorem}

For $T>1$ set $Q_c(T)=\min\{q\ge1:\nn{qc}\le 1/T\}$. Let $\mu(c)$ be the supremum of the exponents $\nu$ for which $|c-p/q|<q^{-\nu}$ has infinitely many reduced solutions. Constants implicit in inequalities may depend on the fixed sequence. The next theorem requires only
\begin{equation}\label{weak}
 x''\text{ has constant sign eventually},\qquad |x''(r)|\asymp r^{-2}.
\end{equation}

\begin{theorem}[Arithmetic bounds]\label{bounds}
Under \eqref{error}, \eqref{floor} and \eqref{weak}, there is a constant $B_0>1$ such that
\begin{equation}\label{sandwich}
 L\min\{\sqrt L,Q_c(L/B_0)\}\ll P(L)
 \ll L\min\{\sqrt L,Q_c(100L)\}.
\end{equation}
Consequently
\begin{align}
 0&<\limsup_{L\to\infty} P(L)/L^{3/2}<\infty,\label{limsup}\\
 P(L)\asymp L^{3/2}&\quad\Longleftrightarrow\quad\inf_{q\ge1} q^2\nn{qc}>0,\label{order}\\
 \liminf_{L\to\infty}\frac{\log P(L)}{\log L}
 &=\min\left\{\frac32,1+\frac1{\mu(c)-1}\right\},\label{exponent}
\end{align}
with $1/\infty=0$.
\end{theorem}

Under \eqref{curv}, if $0<\liminf q^2\nn{qc}<\infty$, the normalized count stays bounded away from zero but does not converge. This is the delicate case of Theorem~\ref{main}. Different distributions of first occurrences could in principle have the same total mass. Section~\ref{jump} rules this out by varying the length through a family of rational approximations. Each resulting limit curve returns to the universal value at both ends of $(0,\infty)$. Its second derivative jumps at every positive integer, with sizes determined by counts of finite Sturmian words. We also obtain uniform approximation on growing intervals of the length parameter.

\subsection{Background and method}
The starting example comes from the exact delay threshold for one-axis substitution coverage \cite{delay}. The recurrent language and counts of occurrences exceeding a given weight were studied in \cite{sturm}. Counting distinct factors requires control of all repetitions of each word.

For the smooth logarithmic example, one can recover the binary increments on the tail from the parities of consecutive floors. Theorem~A of Konieczny and M\"ullner \cite{km} gives a general subexponential complexity bound for bracket words sampled along Hardy field sequences. Deshouillers et al.\ \cite[Theorem~1.3 and Section~4]{dd} use local polynomial approximation for periodic sequences sampled along nonintegral powers. Akiyama \cite[Section~2]{aki} counts balanced words by varying slope and intercept. Yesha \cite[Theorem~1.1]{yes} studies pair correlation for the same logarithmic phase. The order $L^{3/2}$ also occurs for the word with ones at the cubes \cite[Lemma~2.4]{gh}. Here we count the words visited by a single sequence, identifying repetitions through simultaneous comparisons of all prefix sums.

The use of an affine lattice and a unipotent flow has a close precedent in the work of Elkies and McMullen on gaps between square roots modulo one \cite{em}. Here a shift of the starting index acts on both the tangent slope and the intercept. On a window of length $L$ at distance $n$ from the origin, the quadratic term has order $L^2/n^2$ for $n\gg L$. Its size is $1/L$ at $n\asymp H$. We magnify rounding errors by $L$ and count lattice translations preserving the signs of a quadratic function. The limiting lattices can have a vertical period. Their separate treatment is essential for the converse.

Section~\ref{arithmetic} proves Theorem~\ref{bounds} and the tail estimates. Sections~\ref{flows} and~\ref{matches} establish the two limiting laws and the transfer to words. Sections~\ref{universal}--\ref{jump} prove Theorem~\ref{main}. Section~\ref{fib} treats the Fibonacci threshold.

\section{Arithmetic bounds and the tail}\label{arithmetic}
Throughout this section assume \eqref{weak}. Since $A(t+1)-A(t)\to 1/c>1$, we can invert its linear interpolant on a tail. Write $y$ for this inverse. Then
\begin{equation}\label{approx}
 u_n=\fl{y(n)},\quad y(r)=x(r)+O(1/r),\quad x(r)\sim cr,\quad
 b_1/r\le |x'(r)-c|\le b_2/r
\end{equation}
for large arguments and some $0<b_1<b_2$. Indeed, $f''(t)=-x''(f(t))f'(t)^3$ has fixed sign and magnitude comparable to $t^{-2}$. Interpolating $f$ costs $O(t^{-2})$ on each unit interval, and \eqref{error} adds $O(t^{-1})$. The inverse is stable since $f'$ stays away from zero. The last bounds follow by integration to infinity. In particular $x'-c$ has fixed sign and $f'(t)=1/c+O(1/t)$.

The increments are eventually binary. For fixed $L$ one has $y(n+i)=x(n)+ci+o(1)$ uniformly for $0\le i\le L$. The cuts $-ic\bmod 1$ are distinct. At most one comparison is near equality for large $n$, so every late word equals one of the $L+1$ mechanical words obtained by varying the intercept. All occur arbitrarily late. Indeed, each open arc of intercepts has a smaller open subarc that every sufficiently long fixed segment of an irrational rotation meets, uniformly in its starting point. On such a segment the additional drift tends to zero. This also proves the assertion about the recurrent language in Section~\ref{intro}.

\subsection{Ordering the cuts}
Write $U_L(X)$ for the number of different words with at least one start $n\ge XH$, where $X\ge1$.
\begin{lemma}\label{tails}
For a constant $C$ independent of $X$ and $L$,
\begin{equation}\label{swap}
 U_L(X)\ll L\left(1+\#\{1\le d\le L:\nn{dc}\le C/(X\sqrt L)\}\right).
\end{equation}
In particular, with $q=Q_c(100L)$,
\begin{equation}\label{tbound}
 U_L(X)/H\ll X^{-1}+L^{-1/2}+\sqrt L/q.
\end{equation}
If instead a sequence of reduced fractions $p/q$ satisfies $q\asymp\sqrt L$ and $|qc-p|\asymp1/L$, then along these lengths, with constants allowed to depend on the comparison bounds,
\begin{equation}\label{resTail}
 U_L(X)/H\ll X^{-1}+L^{-1/2}.
\end{equation}
\end{lemma}
\begin{proof}
Put $m=\ell_n$. Then $m\ge cXH/2$ and $\ell_{n+i}-m=ci+O(1)$ for $1\le i\le L$ by \eqref{approx}. For each $i$ use all integer labels $(i,r)$ with $r\ge0$ and $|r-ci|\le C_0$, where $C_0$ includes all possible prefix sums. The tests
\[
 \ell_{n+i}\le m+r\quad\Longleftrightarrow\quad
 n-A(m)<D_{i,r}(m):=A(m+r)-A(m)-i
\]
recover the word by taking the smallest true $r$ for each $i$. Sorted by increasing $D$, the true labels form a suffix. There are $O(L)$ suffixes of one order, and each adjacent transposition introduces at most one new suffix.

Follow $m$ separately in each residue class modulo $h_0$, including unvisited values. For $r>r'$ the change in $D_{i,r}-D_{j,r'}$ over one step is
\[
 \int_0^{h_0}\int_{r'}^r f''(m+s+t)\dd t\dd s+O(m^{-2}).
\]
The integral has constant sign and magnitude $\gg(r-r')m^{-2}$. For large $r-r'$ it dominates the error. For bounded $|r-r'|$, also $|i-j|$ is bounded, and the difference converges uniformly to $(r-r')/c-(i-j)$, separated from zero for distinct labels. Thus a pair changes order at most once, even with lexicographic tie-breaking. A change requires
\[
 |(r-r')/c-(i-j)|\ll (1+|r-r'|)/(XH)\ll 1/(X\sqrt L).
\]
For each admissible $|i-j|$ there are $O(L)$ pairs. The number of adjacent transpositions needed between successive orders is the number of inversions. This proves \eqref{swap}.

Dirichlet's theorem gives $Q_c(T)\le\lceil T\rceil$. The nearest numerator yields a reduced fraction by minimality. With $q=Q_c(100L)$, on every block of $q$ consecutive indices the multiples of $c$ lie within $1/(100L)$ of a translated grid of mesh $1/q$. Hence the count in \eqref{swap} is
\[
 \ll (1+L/q)(1+q/(X\sqrt L)+q/L),
\]
which implies \eqref{tbound}. Under the alternative hypotheses of \eqref{resTail}, each admissible $d$ satisfies $\nn{dp/q}\ll1/q$, giving $O(1)$ residue classes modulo $q$. On each, the multiples of $c$ modulo one form a progression of step $qc-p$ and total span $O(1/q)$. At most $O(1+\sqrt L/X)$ terms qualify.
\end{proof}

\subsection{The upper bound near a rational slope}
For $q=Q_c(100L)\ge\sqrt L$, \eqref{tbound} with $X=1$ and the first $O(H)$ starts prove the upper bound in \eqref{sandwich}. Suppose $q<\sqrt L$, let $p$ be the nearest integer to $qc$, and put
\[
 \alpha=p/q,\quad \delta=|c-\alpha|,\quad z(r)=x(r)-\alpha r,\quad e(r)=y(r)-\alpha r.
\]
We have $q\to\infty$ by irrationality. Discard $n<C_1qL$. For $C_1$ sufficiently large and $0\le i\le L$,
\[
 |e(n+i)-e(n)|\le L\delta+b_2L/n+O(1/n)<1/(10q).
\]
Set $J=[b_1/(2\delta),2b_2/\delta]$. Windows meeting an endpoint cost $O(L)$ starts. On each outside component, $z'$ has fixed sign and $|z'(r)|\ge b_1/(2r)$. Over a step of length $q$ this gives a change of magnitude at least $b_1q/(2(r+q))$, dominating the $O(1/r)$ error. Thus $e$ is monotone at step $q$ there.

The intercepts $\alpha n+e(n+i)$ in a window lie in an interval meeting at most one point of $q^{-1}\Z$. Without such a point there are at most $q$ cells modulo one. If it meets $j/q$, only indices with $pi+j\equiv0\bmod q$ have a choice of rounding. For fixed $j\bmod q$ the test on that class switches at most once, in either direction. A common integer shift of all floors has no effect. This gives $O(q+L)$ words outside $J$.

On $J$ the oscillation of $z$ is $O(1)$ by integrating $\delta+b_2/r$. In each residue class modulo $h_0 q$ the quantity $u_n-\alpha n$ has $O(1)$ possible values in a fixed translate of $\Z$. For each relevant level $j$ the test is
\[
 u_n\ge \alpha n+j\quad\Longleftrightarrow\quad n\ge A(\alpha n+j).
\]
Here $t=\alpha n+j$ is integral and $t\asymp n$. At step $h_0q$ it increases by $k=h_0p=o(t)$. The second difference
\[
 A(t+2k)-2A(t+k)+A(t)
 =\int_0^k\int_0^k f''(t+s+w)\dd w\dd s+O(k/t^2)
\]
has constant sign, since the main term has magnitude $\gg k^2/t^2$, $p\to\infty$, and the error follows by telescoping \eqref{error} in steps of $h_0$. By discrete convexity or concavity the test changes at most twice. Hence there are $O(q)$ indices $r$ with $u_{r+h_0 q}\ne u_r+h_0p$ when both indices are in $J$ above the cutoff. After the first $h_0q$ interior starts, compare each window with the one $h_0q$ steps earlier. Each exceptional index affects at most $L+1$ comparisons. This proves the upper bound $O(qL)$.

\subsection{Separating equal words}
We record a form that also controls occurrences arbitrarily far outside the original window of starts.
\begin{lemma}\label{separation}
Let $L=o(N)$, $n\asymp N$. Suppose there are two separated subintervals of $[\gamma L,L]$, with gap at least $\gamma L$ for a fixed $\gamma>0$. Assume that each contains two integer indices $i_+,i_-$ and there are integers $j_+,j_-$ with $0\le y(n+i_+)-j_+\le D/L$ and $-D/L\le y(n+i_-)-j_-<0$, for a fixed $D$. If $w_{n+d,L}=w_{n,L}$, write $K=u_{n+d}-u_n$. Then
\begin{equation}\label{distances}
 |d|\ll N^2/L^2,\qquad |x(n+d)-x(n)-K|\ll1/L
\end{equation}
whenever $n+d\asymp N$. If $N=o(L^2)$, the conclusion holds for every $n+d\ge n_0$, without a prior bound on $d$.
\end{lemma}
\begin{proof}
Equality of words is equivalent to $u_{n+d+i}=u_{n+i}+K$ for $0\le i\le L$. Put $G(r)=x(n+d+r)-x(n+r)-K$ on $[\gamma L,L]$. At a nonnegative test we have $G(i)\ge-C/L$, and at a negative test $G(i)\le C/L$, since both arguments are at least $\gamma L$ and \eqref{approx} applies. For $d\ne0$ the derivative has fixed sign, with
\[
 |G'(r)|\gg\left|\int_{n+r}^{n+d+r}t^{-2}\dd t\right|
 =\frac{|d|}{(n+r)(n+d+r)}\gg\frac{|d|}{N(N+|d|)}.
\]
For increasing $G$ take an early lower bound and a late upper bound. Reverse the choices for decreasing $G$. This gives $|d|\ll N(N+|d|)/L^2$. If $n+d\asymp N$ the first claim follows directly. Otherwise absorb the term in $|d|$ when $N=o(L^2)$, obtaining also $n+d\sim n$. Now $|G'|\ll |d|/N^2$ on the entire window, giving the second bound by integration. The case $d=0$ is immediate.
\end{proof}

\subsection{The lower bound}
Use the two intervals $[L/16,5L/16]$ and $[11L/16,15L/16]$. Call $n\in[N,2N]$ good if in each interval $x(n+i)$ lies on both sides of integers at distances between $1/L$ and $D/L$ for some fixed large $D$. For $L=o(N)$ these tests pass to $y$ with bound $(D+1)/L$. It suffices to find $\gg N$ good starts, each with $O(1)$ copies in the band.

Suppose first $q=Q_c(L/B_0)\le\sqrt L$, where $B_0$ will be fixed below. Use $\alpha=p/q$ with $|c-\alpha|\le B_0/(qL)$ and $N=\theta qL$. For $\theta B_0<b_1/6$ and $N\le r\le3N$,
\[
 b_1/(6N)\le|z'(r)|\le(b_2+\theta B_0)/N,\qquad z(r)=x(r)-\alpha r .
\]
Remove $q$ positions at each end of each interval. On what remains, $z(n+i)$ varies by at least $b_1/(30\theta q)>4/q$ for small enough $\theta$. Choose an interior level $j/q$ with margin at least $1/q$. On $s=n+i$ with $ps\equiv-j\bmod q$, $z(s)$ crosses this level in steps of magnitude $\asymp q/N\asymp1/L$. Since $L/q\to\infty$, one can take on each side the first point at distance at least $1/L$ from the level. Thus every start is good.

By \eqref{distances}, $|d|\ll q^2$ and $\nn{\alpha d}\ll 1/L+|d|/N\ll q/L\le1/q$. There are $O(1)$ residue classes of $d$ modulo $q$. On each, $z(n+d)-z(n)$ varies by $O(q/L)=o(1)$, monotonically in steps of magnitude $\gg q/N$. The second condition in \eqref{distances} requires distance $O(1/L)$ from the fixed translate $\Z-\alpha d$. Only $O(1)$ values of $d$ remain.

Now suppose $Q_c(L/B_0)>\sqrt L$. Put $N=\theta_0 H$, $T=\fl{L/8}$ and $\alpha_n=x'(n)$. Each $\alpha_n$ admits a reduced approximation $p/q$ with $q\le T$ and $|\alpha_n-p/q|\le1/(qT)$. For $q\le\sqrt L$ this would give $\nn{qc}\le(b_2/\theta_0+9)/L$, excluded by taking $B_0>b_2/\theta_0+9$.

Discard starts admitting such an approximation with $\sqrt L<q<\gamma_0 L$. In a dyadic block $Q\le q<2Q$ beginning at $Q\ge\sqrt L$ all candidates lie within $(b_2+9)/N$ of $c$ if $0<\theta_0<1$. Distinct reduced fractions are at least $1/(4Q^2)$ apart. Each accounts for $O(1+N^2/(QL))$ starts by monotonicity and $|x''|\gg N^{-2}$. The discarded proportion is at most
\begin{equation}\label{dyadic}
 C\sum_Q\left(\frac1N+\frac{Q^2}{N^2}+\frac N{QL}+\frac QL\right)
 \le C'(\theta_0+\gamma_0)+o_{\theta_0}(1).
\end{equation}
The constants are independent of $\theta_0,\gamma_0$. Choose these small enough to make the main term less than $1/3$, then choose $B_0$ as above, and finally $\theta$ for the first case.

For a remaining start $q\ge\gamma_0L$. Each test interval contains $q$ consecutive indices. On each block, translate the grid by the tangent value at its initial index. The grid error is at most $1/T$ and the Taylor error is $O(L^2/N^2)=O(1/L)$. Taking $D$ larger than twice the scaled errors plus $2+1/\gamma_0$ gives both signs with the required margins. Finally \eqref{distances} implies $|d|\ll L$ and $\nn{d\alpha_n}\ll1/L+d^2/N^2\ll1/L$. Each of $O(1)$ blocks of $q$ successive values of $d$ has only $O(1)$ solutions by the translated grid estimate. This proves \eqref{sandwich}.

\subsection{Consequences}
For any convergent $p/Q$ and $L=\fl{Q^{3/2}}$, for every fixed $C>0$ and all $1\le q\le C\sqrt L<Q$,
\begin{equation}\label{conv}
 \nn{qc}\ge 1/Q-q/Q^2,\qquad
 \min_{1\le q\le C\sqrt L} L\nn{qc}\longrightarrow\infty .
\end{equation}
This proves \eqref{limsup}. If $\eta=\inf q^2\nn{qc}>0$, then $Q_c(L/B_0)\ge\sqrt{\eta L/B_0}$. If $\eta=0$, take a sequence with $q^2\nn{qc}\to0$ and put
\begin{equation}\label{smalllength}
 L=\fl{1/(100\nn{qc})}.
\end{equation}
Then $Q_c(100L)\le q=o(\sqrt L)$. This proves \eqref{order}.

For $\mu=\mu(c)<\infty$ we have eventually $\nn{qc}\ge q^{1-\mu-\eps}$ for each $\eps>0$, by reducing fractions if needed. Thus $Q_c(L/B_0)\ge (L/B_0)^{1/(\mu-1+\eps)}$ for large $L$. This proves the lower estimate in \eqref{exponent} after letting $\eps\downarrow0$. For $\mu=\infty$ use $P(L)\gg L$. The upper estimate follows from $P(L)\ll H$ when $\mu\le3$. For $3<\nu<\mu$ choose infinitely many $q$ with $\nn{qc}<q^{1-\nu}$. Then \eqref{smalllength} gives $L\gg q^{\nu-1}$ and $P(L)\ll Lq\ll L^{1+1/(\nu-1)}$. Let $\nu\uparrow\mu$. This completes the proof of Theorem~\ref{bounds}.

\section{Local limits of affine lattices}\label{flows}
We assume \eqref{curv} from now on. Fix a compact interval $I=[a_1,a_2]\subset(0,\infty)$ of positive length. For $n\in HI\cap\Z$ write
\[
 v=n/H,\qquad \alpha_n=x'(n),\qquad \kappa(v)=-\beta/v^2.
\]
Let $X_2=\SL(\R)/\SL(\Z)$ and $Y=\ASL(\R)/\ASL(\Z)$, where $\ASL(\R)=\SL(\R)\ltimes\R^2$ acts on column vectors on the left. The invariant probability $m$ on $Y$ is obtained by taking a Haar random unimodular lattice $\Lambda$ and a uniform translate $\Xi=\Lambda+\xi$ modulo $\Lambda$. Our states are
\begin{equation}\label{state}
 \Lambda_{n,L}=\{(i/L,L(i\alpha_n-j)):i,j\in\Z\},\qquad
 \Xi_{n,L}=\Lambda_{n,L}+(0,Lx(n)).
\end{equation}
Integration of \eqref{curv} gives $x'(r)=c+\beta/r+o(1/r)$. For every fixed $C$, uniformly for $|i|\le CL$ and $j\in\Z$,
\begin{equation}\label{taylor}
 L(y(n+i)-j)=L(x(n)+i\alpha_n-j)+\tfrac12\kappa(v)(i/L)^2+o(1).
\end{equation}
Indeed $L^3x''(n+r)=\kappa(v)+o(1)$ uniformly for $|r|\le CL$, since $H^2=L^3$. Use Taylor's integral remainder and $L/H=o(1)$ in \eqref{approx}.

\subsection{Invariance of every probability limit}
Let $\nu_L$ be the law of $(v,\Xi_{n,L})$ for $n$ uniform in $HI\cap\Z$.
\begin{lemma}\label{invariance}
For any weak probability limit of $\nu_L$, the first coordinate is uniform on $I$ and almost every conditional law at $v$ is invariant under the flow
\begin{equation}\label{flow}
 g_s^k(t,w)=(t-s,w+kst-ks^2/2),\qquad k=\kappa(v),\quad s\in\R .
\end{equation}
\end{lemma}
\begin{proof}
The first claim follows from Riemann sums. For $d=\fl{sL}$ reindex $i$ as $i-d$ in the new state. The exact transformation from $\Xi_{n,L}$ to $\Xi_{n+d,L}$ is
\[
 (t,w)\longmapsto
 \left(t-\frac dL,\ w+L^2(\alpha_{n+d}-\alpha_n)t+
 L[x(n+d)-x(n)-d\alpha_{n+d}]\right).
\]
Its coefficients converge uniformly on the band to those in \eqref{flow}. In particular the last term tends to $-ks^2/2$ by Taylor expansion at $n+d$. The shift changes $v$ by $O_s(L/H)$ and loses $O_s(L)$ terms at the endpoints. Testing against a continuous compactly supported function and using tightness along the convergent subsequence gives invariance under $(v,\Xi)\mapsto(v,g_s^{\kappa(v)}\Xi)$. Disintegrate over $v$ for rational $s$ first, intersect the resulting full measure sets and use continuity in $s$. Direct composition gives $g_s^kg_r^k=g_{s+r}^k$.
\end{proof}

\subsection{The Haar limit}
Along a sequence of lengths consider the condition
\begin{equation}\label{avoid}
 \min_{1\le q\le C\sqrt L} L\nn{qc}\to\infty\qquad\text{for every fixed }C>0 .
\end{equation}

\begin{proposition}\label{haar}
The laws $\nu_L$ converge to $\dd v\,m(\dd\Xi)/|I|$ along a sequence of lengths if and only if \eqref{avoid} holds along that sequence. For all lengths this is equivalent to $q^2\nn{qc}\to\infty$.
\end{proposition}
\begin{proof}
Assume \eqref{avoid}. For fixed $R>0$ and $0<\eta\le1$ we bound the probability that $\Lambda_{n,L}$ contains a nonzero $(t,w)$ with $|t|<\eta,\ |w|<R$. For $L>R$ the corresponding $i$ cannot be zero. Reducing $j/i$ gives a fraction $p/q$ satisfying
\[
 q\le\eta L,\qquad |\alpha_n-p/q|\le R/(qL).
\]
Uniformly over candidates even for $\eta=1$, $q/\sqrt L\to\infty$. Otherwise $L\nn{qc}\le R+O_I(q/\sqrt L)$ contradicts \eqref{avoid}. Let $q_*$ be the smallest candidate denominator for $\eta=1$ over the whole band, omitting lengths with no candidates. All fractions are within $O_{I,R}(1/H)$ of $c$. On $Q\le q<2Q$ there are $O_{I,R}(1+Q^2/H)$ of them by spacing. Each concerns $O_{I,R}(1+H^2/(QL))$ starts by the derivative bound on $\alpha_n$. Summing as in \eqref{dyadic} from $Q=q_*$ up to $\eta L$ gives a probability
\[
 \ll_{I,R}\frac{\log L}{H}+\frac{L^2}{H^2}+\frac{\sqrt L}{q_*}+\eta.
\]
At $R=1$ this controls short vectors. Mahler's compactness criterion gives tightness on $X_2$, hence on $Y$ since the projection is a locally trivial bundle with compact torus fibers. For fixed $R$ the rectangle event is open. The Portmanteau inequality therefore gives the same $O_{I,R}(\eta)$ bound for any limit. Letting $\eta\downarrow0$ and taking the union over integral $R$, the limiting linear lattice almost surely has no nonzero vertical vector.

Fix a typical $v$ and a typical ergodic component under \eqref{flow} of the conditional law in Lemma~\ref{invariance}. The exclusion of vertical vectors persists almost surely on these components. We use Ratner's measure classification theorem \cite{rat}, in the form of \cite[Remark~1.3.5 and Corollary~1.3.7]{morris}, also \cite[Section~2.6]{em}. An ergodic invariant probability for an Ad-unipotent one-parameter group on a Lie group modulo a lattice is the invariant probability on a closed finite-volume orbit of a connected subgroup containing that flow. Inversion exchanges the left and right quotient conventions. In homogeneous coordinates the matrices in \eqref{flow} are unipotent, so conjugation on matrices, and hence its restriction to the Lie algebra, is unipotent.

The projection to $X_2$ is ergodic for the full lower shear group $U$ since $k\ne0$. By Ratner the connected subgroup on the base is $U$, the lower triangular group with positive diagonal, or $\SL(\R)$. Indeed adjoining to $E_{21}$ a traceless matrix with nonzero upper right entry generates the entire Lie algebra by commutators. The triangular group is nonunimodular and has no lattice. A finite-volume $U$-orbit is periodic. If $U_T\Lambda=\Lambda$ for a nontrivial shear, applying $U_T-\mathrm{Id}$ to a nonvertical vector gives a nonzero vertical vector in $\Lambda$. Thus the projection is Haar.

Apply Ratner on $Y$. The connected subgroup $J$ supporting the component projects onto $\SL(\R)$. Otherwise the projection differential has rank less than three, as full rank gives an open subgroup of a connected group. The projected orbit would then be covered by countably many lower-dimensional smooth patches, contrary to its Haar projection. The kernel $J\cap\R^2$ is invariant under $\SL(\R)$ and is either trivial or all translations. In the first case the unique lift of $-\mathrm{Id}$ is central. It has a unique fixed point in the plane, which all of $J$ must fix. This contradicts the horizontal translation in \eqref{flow} for $s\ne0$. Hence $J=\ASL(\R)$ and the component is $m$. Tightness and uniqueness prove convergence.

Conversely, if \eqref{avoid} fails, infinitely often there are $q\le C\sqrt L$ and $p$ with $L|qc-p|$ bounded. For every $n$ in the band, $(q/L,L(q\alpha_n-p))$ is a nonzero vector with first coordinate tending to zero and second coordinate uniformly bounded by some $R$. For each $\eta>0$ the event of a nonzero vector in $[-\eta,\eta]\times[-R,R]$ is closed. Indeed along converging bases the relevant integer coordinates stay bounded, and a fixed nonzero integer vector cannot have zero limit. Any probability limit on this subsequence has a nonzero vertical vector almost surely, by intersecting over $\eta\downarrow0$. This excludes Haar. Finally failure of \eqref{avoid} forces bounded $q^2\nn{qc}$ along some $q\to\infty$. The converse for the full sequence follows by taking $L=q^2$.
\end{proof}

\subsection{A vertical period at the critical scale}
For $h>0$ let $m_h$ be the law of the affine lattice
\begin{equation}\label{columns}
 \left\{\left(\frac{j+u}{h},h(A+Bj+\ell)\right):j,\ell\in\Z\right\},
 \qquad 0\le u,A,B<1
\end{equation}
with independent uniform parameters. Its linear lattice has primitive vertical vector $(0,h)$.

\begin{proposition}[The law at a vertical period]\label{resonance}
Suppose along a sequence of lengths there are coprime $p,q$, $q>0$, with
\begin{equation}\label{res}
 q/\sqrt L\to a>0,\qquad L(qc-p)\to\delta\ne0 .
\end{equation}
Then $\nu_L$ converges to $\dd v\,m_{h(v)}(\dd\Xi)/|I|$ with $h(v)=|\delta+a\beta/v|$. Its value at a possible zero of $h$ is immaterial.

More precisely, for fixed $h>0$ the law $m_h$ is invariant under \eqref{flow}. It is the unique invariant probability on the set of affine lattices with primitive vertical vector $(0,h)$ in the linear lattice if and only if $k/h^3$ is irrational.
\end{proposition}
\begin{proof}
\emph{Tightness and support.}
By \eqref{state} and coprimality the linear lattice contains the primitive vector
\[
  (q/L,L(q\alpha_n-p))=(o(1),\delta+a\beta/v+o(1))
\]
uniformly on $I$, since $Lq/H=q/\sqrt L$. Excluding an interval of radius $\epsilon$ about a possible zero costs at most $2\epsilon/|I|+O(1/H)$ in probability. On the remainder the vector has length between $r>0$ and $R<\infty$ for all large $L$. Parallel nonzero vectors have length at least $r$, and independent ones at least $1/R$ by the integral determinant. Mahler's criterion and the compact torus fibers give tightness.

Take any convergent subsequence and realize convergence almost surely by the Skorokhod representation theorem. At any limit with $h(v)>0$ the displayed vectors have bounded integer coordinates in converging local bases. A constant subsequence of these primitive integer pairs gives a primitive limit vector, up to sign $(0,h(v))$. Thus almost every conditional law at $v$ is carried by the indicated set, and by Lemma~\ref{invariance} it is invariant for all real times simultaneously.

\emph{Coordinates and the invariant law.}
Fix $h>0$. Complete $(0,h)$ to a basis with other vector $(1/h,hB)$, unique modulo the vertical period. Reduce the horizontal translate to $[0,1/h)$ and then the vertical translate to $[0,h)$. This gives the unique coordinates $(u,B,A)$ of \eqref{columns} in $[0,1)^3$. These are Borel coordinates, since the parametrization is a Borel injection between standard Borel spaces.

Write $\omega=k/h^3$, $d=hs$, and $l=\fl{u-d}$. Substituting into \eqref{flow} and replacing the column index $j$ by $j+l$ gives
\[
 u'=u-d-l,\quad B'=B+\omega d,\quad
 A'=A-l(B+\omega d)+\omega(du-d^2/2),
\]
where the last two entries are read modulo one. The map preserves product Lebesgue measure by successive translations. If $D\omega\in\Z$ for some integer $D>0$, then $\exp(2\pi i D(B+\omega u))$ is invariant. Weighting $m_h$ by one plus half the real part of this character gives a distinct invariant probability.

Now suppose $\omega$ irrational and let $\mu$ be any invariant probability in these coordinates. Its $(u,B)$ marginal is invariant under $(-d,\omega d)$ for every real $d$. Every nonconstant Fourier coefficient therefore vanishes, and this marginal is uniform on the two-torus. At $d=r\in\Z$ the third coordinate becomes
\[
                 A'=A+rB+\omega(ru+r^2/2)\pmod1 .
\]
For a character $\chi=\exp(2\pi i(p_1u+p_2B+p_3A))$ with integer frequencies and $p_3\ne0$, its translates $\chi\circ g_{r/h}^k$, $r=0,1,\ldots$, are orthonormal in $L^2(\mu)$. Indeed the product of one translate with the conjugate of another cancels $A$ and has nonzero integer frequency $p_3(r-r')$ in $B$. Invariance makes their means equal. Bessel's inequality against the constant function gives $M|\int\chi\dd\mu|^2\le1$ for every $M$. Hence $\mu=m_h$.

Finally $\omega(v)=-\beta v/|\delta v+a\beta|^3$ is irrational for almost every $v$. For any prescribed rational value, on either side of the possible pole the equation reduces to a nonzero polynomial of degree at most three. The exceptional set is countable. Thus the conditional laws are unique almost everywhere. Tightness now gives the claimed convergence.
\end{proof}

\section{From sign comparisons to distinct factors}\label{matches}
For $k\ne0$ put $F_k(t,w)=w+kt^2/2$ and $\sigma_0(r)=\ind_{\{r\ge0\}}$. For an affine lattice $\Xi=\Lambda+\xi$, let $\calR_k(\Xi)$ consist of those $(s,z)\in\Lambda$ for which
\begin{equation}\label{compat}
 \sigma_0(F_k(t,w))=\sigma_0(F_k(t+s,w+z))
 \quad\text{for all }(t,w)\in\Xi,\quad 0\le t\le1.
\end{equation}
Only the original point is restricted to the strip. Put
\[
 M_k=\#\calR_k,\qquad R_k=\#\{(s,z)\in\calR_k:s<0\},\qquad B_k=\ind_{\{R_k=0\}}.
\]
The origin is always compatible. We allow infinite counts, with $1/\infty=0$. All these observables are Borel since in local charts the points are indexed by integer pairs. With $m$ as in Section~\ref{flows}, define
\begin{equation}\label{density}
                 p(k)=\int_Y B_k(\Xi)\dd m(\Xi).
\end{equation}

Call $(k,\Xi)$ regular if $\Xi$ misses the lines $t=0,1$ and the entire parabola $F_k=0$. For fixed $k$ this holds almost surely for $m$ and each $m_h$ by uniform translation. We distinguish states with at least two distinct abscissae in the open strip from the remaining states.

\begin{lemma}[Stability of the comparison test]\label{regular}
At every regular state the functions $B_k$ and $1/M_k$ are jointly continuous in $(k,\Xi)$. With at least two abscissae in the strip, $M_k$ and $R_k$ are finite and locally constant. With fewer than two, $R_k=M_k=\infty$.
\end{lemma}
\begin{proof}
If $\Lambda$ has no nonzero vertical vector, every open vertical strip contains points arbitrarily far up and down. Indeed, for a basis $(a_1,b_1),(a_2,b_2)$ the ratio $a_2/a_1$ is irrational. In a narrower strip of width less than $|a_1|$, density modulo one yields second coefficients $j$ arbitrarily large in both directions. The first coefficient is $-ja_2/a_1+O(1)$ and the ordinate is $j(b_2-b_1a_2/a_1)+O(1)$ with nonzero leading coefficient. If there is a vertical period, each occupied column has points of both signs.

With at least two abscissae choose two open intervals with disjoint closures inside $(0,1)$, each with a point of each sign. These four strict tests persist in a neighborhood. If their absolute $F_k$-values are bounded by $D$ and the intervals have gap $\gamma>0$, the displacement
\[
                 D_{s,z}(t)=z+ks^2/2+kst
\]
is bounded below by $-D$ at the positive tests and above by $D$ at the negative tests. Comparing opposite tests in the two intervals in both orders gives $|ks|\le 2D/\gamma$ and $|D_{s,z}(0)|\le D+2D/\gamma$. Thus all compatible vectors lie in a locally fixed compact rectangle because $k$ stays away from zero.

Only bounded $|w|$ need be tested for these candidates, since outside a fixed strip the two signs agree automatically. Choose compact rectangles with boundaries free of the relevant limit points and vectors. In local bases there are finitely many tests, and their strict signs persist since every translated point is again in $\Xi$. A nonzero vertical vector cannot be compatible when there is a column, as shifting by a nonzero integral number of vertical steps changes at least one sign. Thus every compatible nonzero vector has stable time direction. The origin remains the origin.

With fewer than two abscissae the lattice necessarily has a primitive vertical period $h$. In an empty strip every vector works. For one column at $t_0$ let $r\in(0,h)$ be the smallest positive $F_k$ there. For each $s=-j/h$, $j\ge1$, the corresponding $z$ run over a translate of $h\Z$. The condition is $-r\le D_{s,z}(t_0)<h-r$, giving exactly one $z$, with strict tests by regularity. Any finite list of these negative vectors persists by the same compact test argument for a fixed list. This gives continuity of both bounded observables.
\end{proof}

\begin{lemma}[Localization of all copies]\label{transfer}
Suppose $L\to\infty$ and $(n/H,\Xi_{n,L})\to(v,\Xi)$ with $v>0$ and $(k,\Xi)$ regular for $k=\kappa(v)$. If at least two abscissae lie in the open strip, then eventually every copy of $w_{n,L}$ starts within $O(L)$ of $n$. The total number of copies and the number of earlier copies eventually equal $M_k(\Xi)$ and $R_k(\Xi)$, respectively. If there are fewer than two abscissae, the number of earlier copies tends to infinity. The same count conclusions hold when starts are restricted to $HI$ and $v$ is interior to $I$.
\end{lemma}
\begin{proof}
Assume first that two separated intervals with the four tests of Lemma~\ref{regular} exist. Their discrete counterparts satisfy the hypotheses of Lemma~\ref{separation} with $N=H$, by \eqref{taylor}. The intervals are bounded away from zero, so the comparison in Lemma~\ref{separation} never uses the inverse near its initial endpoint. Since $H=o(L^2)$, every copy at $n+d\ge n_0$ satisfies $|d|\ll L$ and $|x(n+d)-x(n)-K|\ll1/L$, with $K=u_{n+d}-u_n$. Only now do we apply Taylor's formula to this shift. It gives
\begin{equation}\label{candidate}
 (s,z)=(d/L,L(d\alpha_n-K))\in\Lambda_{n,L},\qquad |s|+|z|\ll1 .
\end{equation}
The constants depend on the limiting state and are uniform over all copies.

Choose a rectangle containing these vectors and all limiting compatible vectors in its interior, avoiding limit vectors on its boundary. Each discrete vector in it corresponds to a unique pair of integers $d,K$. All such shifts are admissible eventually, also in $HI$ when $v$ is interior. Equality of words with this shift and this $K$ means that the two tests
\[
            y(n+i)\ge j,\qquad y(n+d+i)\ge j+K
\]
agree for every $0\le i\le L$ and every $j\in\Z$. The test at $i=0$ forces $K$ uniquely. By \eqref{state} and \eqref{taylor} the scaled differences from the thresholds are $F_{\kappa(n/H)}$ at $(t,w)$ and $(t+s,w+z)$ up to uniform $o(1)$ errors. Their signs agree automatically for large $|w|$. On the remaining compact region the points and vectors correspond one-to-one in local charts. Regularity stabilizes all comparisons, including strip membership. Nonzero vertical candidates at the limit fail a strict test. This proves the claimed counts.

With fewer than two abscissae take an arbitrary finite collection of distinct compatible vectors with distinct negative first coordinates from Lemma~\ref{regular}. For this fixed list the same bounded comparison applies without any prior localization. Their discrete counterparts give distinct earlier starts. Let the size of the list tend to infinity.
\end{proof}

\subsection{A counting identity}
Let $P_I(L)$ count words with a start in $HI$. For a start in this band write $M^I_{n,L}$ for its multiplicity there and $R^I_{n,L}$ for the number of strictly earlier copies there. Then for each integer $j\ge0$,
\begin{equation}\label{finite}
 P_I(L)=\sum_{n\in HI\cap\Z}\frac1{M^I_{n,L}}
       =\sum_{n\in HI\cap\Z}\ind_{\{R^I_{n,L}=0\}}
       \ \ge\sum_{n\in HI\cap\Z}\ind_{\{R^I_{n,L}=j\}}.
\end{equation}
A word with $r$ copies contributes $r$ weights $1/r$ and has exactly one occurrence of each rank $0,\ldots,r-1$.

Under either Proposition~\ref{haar} or Proposition~\ref{resonance}, let $m_v$ denote the corresponding conditional law. The product $I\times Y$ is Polish. By the Skorokhod representation theorem the converging laws can be realized with almost sure convergence. At each fixed $L$ the coordinate $n/H$ determines $n$ and hence all discrete counts. The limit is almost surely regular with $v$ interior. Lemma~\ref{transfer}, bounded convergence and $\#(HI\cap\Z)/H\to |I|$ yield
\begin{align}
 \lim_{L\to\infty}\frac{P_I(L)}H
 &=\int_I\int_Y B_{\kappa(v)}\dd m_v\dd v
 =\int_I\int_Y M_{\kappa(v)}^{-1}\dd m_v\dd v \notag\\
 &\ge\int_I m_v\{R_{\kappa(v)}=j\}\dd v .\label{band}
\end{align}
In particular the argument does not require uniform integrability of the multiplicities.

\begin{proposition}\label{global}
In either regime, with $p_v=\int B_{\kappa(v)}\dd m_v$, one has
\[
 V_L(u)\longrightarrow \int_0^u p_v\dd v\quad\text{uniformly on }[0,\infty],
 \qquad |\LL_L\triangle\LL_L^0|=o(H).
\]
\end{proposition}
\begin{proof}
At most $\epsilon H+O(1)$ starts precede $\epsilon H$. Apply \eqref{band} on $[\epsilon,u]$ then let $\epsilon\downarrow0$. At the other end, \eqref{avoid} implies $Q_c(100L)/\sqrt L\to\infty$, so \eqref{tbound} gives $\limsup U_L(X)/H\ll1/X$. In the resonant case use \eqref{resTail}. This also bounds $\int_X^\infty p_v\dd v$ by taking finite bands and then increasing the upper endpoint. The uniform tail bound and monotonicity on compact intervals with continuous limit prove the first claim.

A disagreement between $\fl{y(n+i)}$ and $\fl{x(n+i)}$ on a compact band forces $|x(n+i)-j|\ll1/H$ for an integer $j$. For any $0\le i\le L$ this requires a point of $\Xi_{n,L}$ in the strip with $|F_{\kappa(n/H)}|=o(1)$. All such points stay in a compact set. They cannot persist along a sequence converging to a regular state. The preceding coupling therefore gives $o(H)$ starts with any disagreement in the entire window. The smooth threshold has $u_n^0=\fl{x(n)}$ on the tail. Each disagreeing start costs at most two words in the symmetric difference. Bound the early starts as above and use the tail estimate separately for each sequence.
\end{proof}

\section{The universal law and bounds for its density}\label{universal}
Reflection $(t,w)\mapsto(t,-w)$ preserves $m$ and each $m_h$. It changes $k$ to $-k$ and reverses both signs away from the parabola. Thus $p$ is even. By Lemma~\ref{regular}, under $m$ the counts $M_k,R_k$ are finite almost surely, since the base almost surely has no vertical vector. Hence $p$, $\int M_k^{-1}\dd m$ and $m\{R_k=j\}$ are continuous for $k\ne0$ by bounded convergence. Apply \eqref{band} in the Haar case, for instance with $x(r)=cr+\log r$ and $c=(\sqrt5-1)/2$. For this $c$, $\nn{qc}\gg1/q$ by the quadratic norm. Varying $I$ and using continuity gives, for every $k\ne0$,
\begin{equation}\label{rank}
     p(k)=\E_m[M_k^{-1}]>0,\qquad \PP_m(R_k=j)\le p(k)\quad(j\ge0).
\end{equation}
Proposition~\ref{global} and the substitution $v=\sqrt b\,u$ now give \eqref{vlimit} and \eqref{asymp} under \eqref{avoid}. This proves sufficiency and the assertion about convergents by \eqref{conv}.

\subsection{An upper estimate by averaging the slope}
Take $x(r)=cr+\log r$ and integrate in $c$ uniformly over $(0,1)$. For almost every $c$, $q^2\nn{qc}\to\infty$ by Borel--Cantelli applied for each positive integer $M$ to $\nn{qc}\le M/q^2$. Thus $P_I(L)/H$ converges to $\int_I p(1/v^2)\dd v$ almost everywhere.

For $r\in[a_1H,a_2H]$ real, the $L+1$ cuts
\[
          \theta=-ci-\log(1+i/r)\pmod1,\qquad 0\le i\le L ,
\]
partition the intercept circle. On an open arc the floors of $\theta+ci+\log(1+i/r)$, modulo common integer translation, are constant. They determine the word, and the actual start $n$ uses $\theta=\{x(n)\}$ at $r=n$. A cut takes the value immediately to its right, including at a coincidence. The words of the arcs persist as $r$ varies without crossings. At a meeting of $s$ cuts the two outside arcs persist locally, and at most $s-1\le\binom{s}{2}$ new arcs open up. This follows by lifting a small neighborhood of the meeting to the line. Endpoint coincidences can be handled by extending the parameter interval slightly, or ignored for almost every $c$.

For $i>j$ the relative displacement is strictly monotone and has range of length at most
\[
 \int_{a_1H}^{a_2H}\frac{i-j}{(r+i)(r+j)}\dd r
 \le\frac{i-j}{H}(1/a_1-1/a_2)<1
\]
for large $L$. Since $(i-j)c$ is uniform modulo one, this bounds the crossing probability. The initial order costs $L+1$ words. Fatou's lemma and $\sum_{0\le j<i\le L}(i-j)=L(L+1)(L+2)/6$ give
\[
 \int_I p(1/v^2)\dd v\le\liminf_L\int_0^1\frac{P_I(L)}H\dd c
 \le \frac{1/a_1-1/a_2}{6}.
\]
Continuity gives $p(k)\le k/6$ for $k>0$.

\subsection{Lower estimates from two triangles}
For a bounded Borel set $S$ of area $A$, the point count $N_S$ of a Haar random affine lattice has mean and variance $A$. Integrating first over the translation gives the mean and, for the second factorial moment, $\sum_{\lambda\in\Lambda\setminus\{0\}}|S\cap(S-\lambda)|$. Siegel's mean value formula \cite{siegel} makes the average of this sum $A^2$. Cauchy--Schwarz gives $\PP(N_S=0)\le1/(1+A)$.

For $k,D>0$ consider two triangles in the area-preserving coordinates $(t,F_k)$,
\[
 0<t<1/2,\quad -D(1-2t)<F_k<0,\qquad
 1/2<t<1,\quad 0<F_k<D(2t-1).
\]
Each has area $D/4$. The event $G$ that both are occupied has probability $g\ge1-8/(D+4)$. On $G$ choose witnesses at $t_-<t_+$. For a compatible vector with $s<0$, write $d=-ks>0$ and $z_0=z+ks^2/2$. Then
\[
 D+(d-2D)t_+<z_0<D+(d-2D)t_- .
\]
Thus $0<d<2D$ and $d-D<z_0<D$. The latter region in $(s,z)$ has area $2D^2/k$. By Siegel's formula on the linear lattice,
\[
       \E[R_k\ind_G]\le 2D^2/k,\qquad
       1-p(k)\le 8/(D+4)+2D^2/k .
\]
Taking $D=(2k)^{1/3}$ gives the large-$k$ estimate in \eqref{est}.

For an independent uniform $U$ on $(0,1)$, \eqref{rank} implies $\PP(R_k+U\le t)\le tp(k)$ for $t\ge0$. Integrating the lower bound $(g-tp(k))_+$ for $\PP(G,\ R_k+U>t)$ yields
\[
 \frac{g^2}{2p(k)}\le \E[(R_k+U)\ind_G]\le 2D^2/k+g/2 .
\]
With $D=12$ we have $g\ge1/2$, and $g^2/(g+576/k)$ is increasing in $g$. This proves $p(k)\ge k/(2k+2304)$. Integrating the bounds $(2+2304v^2)^{-1}$ and $\min(1,1/(6v^2))$ proves the stated estimates for $\CC$. In particular $V_b'(0+)=1$ and $V_b(\infty)-V_b(u)\le b/(6u)$ for $u>0$.

\section{Vertical periods and the converse}\label{jump}
Suppose that condition (i) of Theorem~\ref{main} fails. If $\liminf q^2\nn{qc}=0$, \eqref{smalllength} and \eqref{sandwich} give a subsequence with $P(L)/H\to0$, whereas \eqref{conv} gives a positive limit along another. It remains to consider
\begin{equation}\label{critical}
                 0<\lambda=\liminf_{q\to\infty} q^2\nn{qc}<\infty .
\end{equation}
We first express the resonant probability using a finite number of columns.

\subsection{Quadratic words on the columns}
For $N\ge2$ and $\tau>0$ let $\psi_N(\tau)$ be the probability, for independent uniform $A,B$ modulo one, that there is \emph{no} integer $m\ge1$ for which
\begin{equation}\label{quadratic}
 \fl{G(j-m)}-\fl{G(j)}
 \ \text{is constant for }0\le j<N,\qquad
 G(j)=A+Bj+\tfrac12\tau j^2 .
\end{equation}
Changing $A,B$ by integers has no effect on the event. Set $\psi_0=\psi_1=0$ and denote by $\Psi(h,\tau)$ the linear interpolation of $\psi_N(\tau)$ in $N$ at $h\ge0$.

For Euler's totient function $\phi$, with $\phi(1)=1$, put
\[
  C_N=\sum_{1\le q<N}(N-q)\phi(q),\qquad
  K_N=\frac14\sum_{\substack{qd<N\\ q\ge1,\ d\ge2}}
             \phi(q)q^3(d-1)(N-qd).
\]
Empty sums are zero. The first coefficient counts normalized affine words for $N\ge2$. The second measures the regions where curvature produces additional words.

\begin{lemma}[Column probabilities]\label{psi}
For $h>0,\ k\ne0$ we have
\begin{equation}\label{interpolate}
              \int B_k\dd m_h=\Psi(h,|k|/h^3).
\end{equation}
For $N\ge2$, $\psi_N$ has a locally Lipschitz first derivative on $(0,\infty)$.
\begin{enumerate}
\item[(a)] With $n=N-1\ge1$, we have the exact formula
\[
       \psi_N(\tau)=C_N\tau+K_N\tau^2
       \qquad\left(0<\tau\le\frac{1}{256n^3}\right).
\]
We make no claim of optimality for this bound. For two columns, $\psi_2(\tau)=\tau$ holds exactly for $0<\tau\le1/2$.
\item[(b)] For $0<r_1<r_2<\infty$ there is $N_0$ such that $\psi_N(\tau)=1$ whenever $N\ge N_0$ and $r_1\le N\tau\le r_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Column comparisons.}
By reflection take $k>0$. In \eqref{columns}, the strip contains columns $j=0,\ldots,N-1$ with $N=\fl{h-u}+1$ almost surely. Writing $h=l+\theta$ with $l=\fl h$, we have $N=l+1$ for $u<\theta$ and $N=l$ for $u>\theta$. Set $\tau=k/h^3$. At the point indexed by $(j,\ell)$ we have
\[
  F_k/h=\ell+(A+\tau u^2/2)+(B+\tau u)j+\tau j^2/2 .
\]
Conditional on $u$ the adjusted coefficients are again independent uniform modulo one. A vector going $m$ columns to the left shifts $\ell$ by a freely chosen common integer. Comparing signs for all $\ell$ gives \eqref{quadratic}, hence \eqref{interpolate} also for $N\le1$. For a return in \eqref{quadratic}, subtracting the common integer from $G(j-m)-G(j)$ leaves a value in $(-1,1)$ at each $j$. This affine difference has slope $-m\tau$, so
\begin{equation}\label{finiteM}
                         m\tau(N-1)<2 .
\end{equation}

\emph{Regularity.}
Work in the interior of a compact interval in $(0,\infty)$. For $N\ge2$, \eqref{finiteM} gives a fixed finite list of candidate shifts on this interval. Let $I_*$ be the set of indices of all tested floors, including $0,\ldots,N-1$. At fixed $B$ integrate the no-return indicator over $0\le A<1$ and denote the result by $f_B(\tau)$. Moving from $\tau$ to $\tau'$ changes the floor at $i$ on a set of $A$ of measure at most $i^2|\tau'-\tau|/2$. The functions $f_B$ are therefore Lipschitz with common bound $D=\sum_{i\in I_*}i^2/2$.

For fixed $\tau$ and almost every $B$, the cuts $-iB-i^2\tau/2\bmod1$ for $i\in I_*$ are distinct. Between collisions, including those with the cut at zero, each interval retains its floor data and its length varies affinely in $\tau$. Hence $f_B$ is locally affine there. Dominated convergence gives $\psi_N'(\tau)=\int_0^1 f_B'(\tau)\dd B$. A change of slope between two parameters requires some collision between them. For indices $i\ne j$ its probability in $B$ is at most $|i^2-j^2|\,|\tau'-\tau|/2$, by uniformity of $(i-j)B$ modulo one. Summing over pairs gives $|\psi_N'(\tau')-\psi_N'(\tau)|\le D\sum_{i<j\ \mathrm{in}\ I_*}|i^2-j^2|\,|\tau'-\tau|$, since each derivative of a slice is bounded by $D$.

\emph{First occurrences.}
Write $d_j=\fl{G(j+1)}-\fl{G(j)}$ for $j\in\Z$, and $W_j=(d_j,\ldots,d_{j+N-2})$. A return in \eqref{quadratic} means $W_{-m}=W_0$. Let $D_N(A,B)$ count distinct words $W_j$ starting with zero, over all $j\in\Z$. There are finitely many possible starts since $d_j=0$ requires $|B+(j+1/2)\tau|<1$. We claim that
\[
                 \psi_N(\tau)=\int_0^1\int_0^\tau D_N(A,B)\dd B\dd A .
\]
Indeed let $F(A,B)$ indicate that $d_0=0$ and $W_0$ has no earlier copy. Adding an integer to $B$ adds that integer to every increment. Thus $\sum_{r\in\Z}F(A,B+r)$ is the no-return indicator, the only possible nonzero term being $r=-d_0$. Integrating on the unit square gives the integral of $F$ over $[0,1)\times\R$. Tile the second axis by $[j\tau,(j+1)\tau)$ and translate $A$ modulo one to $G(j)$ at fixed $B\in[0,\tau)$. Since $G(j+i)=G(j)+(B+j\tau)i+\tau i^2/2$, the sum $\sum_j F(G(j),B+j\tau)$ counts each distinct word starting with zero exactly once. Tonelli gives the formula. The same proof applies to any class of words stable under adding a common integer to the letters.

\emph{Two columns.} For $N=2$ and $\tau\le1/2$ take $j_*$ minimizing $G$ on $\Z$. Choose $e\in\{-1,1\}$ with $e(B+j_*\tau)\le0$. The three values at $j_*,j_*+e,j_*+2e$ are nondecreasing, with total rise at most $2\tau\le1$. Two consecutive floors agree. Hence $D_2=1$. For $\tau>1/2$ there is an open set with no equal consecutive floors. Indeed at $B=0$ take $A<1$ sufficiently close to one. If $\tau<2$ the floors at distances $0,1,2$ from zero are respectively $0,1$ and at least $2$, and all later outward steps exceed one. For $\tau\ge2$ the first increase is already at least one and all subsequent steps exceed one. Choose $A$ off the first three cuts and perturb $A,B$ slightly, keeping the later steps above one. This open set meets $0<B<\tau$ in positive measure, proving sharpness since $D_2\le1$.

\emph{The affine count.}
Consider length-$(N-1)$ words of first differences of $\fl{a+ir}$ with arbitrary real $a,r$, normalized by subtracting the first increment from each letter. There are exactly $C_N$ such words. This is the classical count of binary Sturmian factors \cite{mignosi} (see also \cite[Eq.~(1)]{aki}) with the two constant words identified. We include the count to make the normalization explicit.

Increasing $a$ slightly makes all $N$ tests strict. We may then perturb $r$ to an irrational value. Removing the integer parts of $a,r$ preserves the normalization. We first count the binary words with parameters in the open unit square. At a slope with $N$ distinct cuts $-ir\bmod1$, $0\le i<N$, the $N$ intercept intervals give distinct words, since a prefix sum changes at each interior cut. The list is locally constant until cuts meet. At a reduced slope $p/q$ with $2\le q<N$, exactly $q$ strict words remain. They are exactly the words common to the two neighboring lists. Indeed the strict realization set of any given word is open and convex, by the inequalities for its prefix sums. Consequently $N-q$ new words enter at each such crossing and no word can reappear after disappearing. The initial $N$ words and these additions give $1+C_N$. Two distinct binary words differing by a constant must be the two constant words, giving $C_N$ after normalization.

\emph{Uniform realization.}
Assume $n=N-1\ge1$ and $0<\tau\le1/(256n^3)$ for the rest of (a). Call a word affine if it is realized by the first differences of $\fl{a+ir}$ for real $a,r$. This class is stable under adding a common integer. We show that all $C_N$ normalized affine words occur in the count $D_N(A,B)$ for every $A,B$.

For a binary representative of a normalized word, choose a realizing interval of slopes bounded by consecutive Farey fractions $a/b<c/d$ of order $n$. We use $bc-ad=1$ and $b+d>n$. These follow, for instance, by starting with $0/1,1/1$ and inserting mediants as the order increases. For a neighboring pair of determinant one every interior reduced fraction is a positive integral combination of the two pairs, so the first denominator inserted is $b+d$. Put
\[
                P=2a+3c,\quad Q=2b+3d,\quad P(b+d)-Q(a+c)=1.
\]
At slope $P/Q$ the cuts have circular spacings at least $2/Q$. Indeed $Q>n$ and neither $b+d$ nor its negative modulo $Q$ is represented in $[1,n]$, since $Q-(b+d)=b+2d>n$. These are the only differences of indices modulo $Q$ giving a cut difference $\pm1/Q$.

Subtract the first letter from $P/Q$ to obtain the normalized slope $r$, leaving the cuts unchanged. Choose $j\in\Z$ with $|B+j\tau-r|\le\tau/2$. For $0\le i\le Q-1+n$ we have
\[
 |G(j+i)-G(j)-ir|\le (i+i^2)\tau/2
       \le 18 n^2\tau<1/(2Q),
\]
since $Q\le5n$. The $Q$ initial phases of the affine progression form a translated grid of mesh $1/Q$. A phase nearest the midpoint of the desired intercept interval has margin at least $1/(2Q)$ from every cut. The entire word survives the perturbation there. The first-occurrence formula restricted to affine words therefore gives precisely $C_N\tau$.

\emph{Where nonaffine words occur.}
We now use the original probability on $0\le A,B<1$. The argument locating a word allows arbitrary real $B$, as needed for shifted copies. Set $S_i=\fl{G(i)}-\fl{G(0)}$ for $0\le i\le n$ and put
\[
 R_-=\max_{i<j}\frac{S_j-S_i-1}{j-i},\qquad
 R_+=\min_{i<j}\frac{S_j-S_i+1}{j-i}.
\]
An affine realization exists exactly when $R_-<R_+$. Indeed, at slope $r$ the intercept intervals $[S_i-ir,S_i+1-ir)$ intersect exactly when the range of $S_i-ir$ is less than one. The quadratic realization gives $R_- - n\tau<B<R_+$ by subtracting pairs of floor inequalities. Since distinct rationals of denominators at most $n$ are separated by at least $1/n^2$, every nonaffine word has
\[
                 R_-=R_+=r=p/q,\qquad (p,q)=1,\quad q\le n.
\]
At $r$ the closures of the intercept intervals intersect in a singleton $a\in q^{-1}\Z$, since the range is exactly one. A contact is an index $i$ with $a+ir$ integral. The contacts form one progression $t,t+q,\ldots,t+s q$ in $[0,n]$.

Write $A=a+\tau x$, $B=r+\tau y$, and $f(i)=x+iy+i^2/2$. We have $-n<y<0$. There is an index with $a+ir=S_i$ and one with $a+ir=S_i+1$. Thus $f$ takes a nonnegative and a negative value on the contacts. As $|iy+i^2/2|\le n^2/2$ for $0\le i\le n$, this implies $|x|\le n^2/2$. In particular $|\tau f(i)|\le n^2\tau<1/q$, so the noncontact floors are fixed.

At contacts write $+$ for $f(i)\ge0$ and $-$ for $f(i)<0$. A list with at most one sign change is realizable by an arbitrarily small affine perturbation of $a+ir$, preserving every noncontact floor. Since the negative set of a convex function is an interval, a nonaffine word must have sign $+$ at both end contacts and a nonempty interior block of signs $-$. Conversely, these signs force nonaffinity. An affine realization, after adjusting the intercept by a common integer, would have nonnegative displacement at the end contacts and negative displacement between them.

These regions may be counted on the torus. Indeed the sign pattern itself places the minimum of $f$ strictly between the end contacts, giving $-n<y<0$ and then $|x|\le n^2/2$ as before. Hence the whole region is within the stated bounds. Integer changes of the lifts preserve nonaffinity and the return test. The possible centers $(a,r)$ modulo one have distinct slopes at least $1/n^2$ apart, or distinct intercepts at least $1/q$ apart at the same slope. The respective widths $n\tau$ and $n^2\tau$ preclude any overlap, including across the boundary of the square.

\emph{No earlier copy of a nonaffine word.}
Return to $0\le A,B<1$, so $\fl{G(0)}=0$. Suppose $W_{-m}=W_0$ with $m\ge1$. The prefixes $S_i$ are unchanged, so the same $r,a$ apply to $B'=B-m\tau$ and $A'=G(-m)-K$ with $K=\fl{G(-m)}$. Both slopes lie in $(r-n\tau,r)$, hence $m<n$. Both intercepts are within $n^2\tau/2$ of $a$, whence
\[
        |K+mr|\le |A-A'|+m|B-r|+m^2\tau/2
                 \le (5/2)n^2\tau<1/q .
\]
Thus $K=-mr$ and $q\mid m$. The new displacement divided by $\tau$ is exactly $f(i-m)$. At the first negative contact $i_*$, both $f(i_*)$ and $f(i_*-m)$ must be negative. Since $m\ge q$, convexity forces $f(i_*-q)<0$, a contradiction. This also covers $i_*-m<0$.

\emph{Area of the extra words.}
For a progression with $s\ge2$ write
\[
 f(t+jq)=q^2(v-ju+j^2/2),\qquad
 u=-(t+y)/q,\quad v=f(t)/q^2 .
\]
The area element in $(A,B)$ is $\tau^2 q^3\dd u\dd v$. We need $0<u<s$, nonnegative endpoint values and some negative interior value. At fixed $u$ the allowed length in $v$ is
\[
 \max_{0\le j\le s,\ j\in\Z}(ju-j^2/2)-\max(0,su-s^2/2)
     =\tfrac12\big(\min(u,s-u)^2-\nn{u}^2\big).
\]
Integrating from $0$ to $s$ gives $(s^3-s)/24=\binom{s+1}{3}/4$. For each of the $\phi(q)$ reduced slopes modulo one, including $0/1$, the intercepts $a=-tr\bmod1$ correspond to the residue classes $0\le t<q$. The binomial coefficient counts triples of indices in that class. A triple with extreme indices $dq$ apart has $N-dq$ possible starts and $d-1$ choices for the middle index. Summing the areas therefore gives $K_N\tau^2$. The absence of returns makes this the full nonaffine contribution to $\psi_N$.

\emph{Uniform absence of returns.}
For (b), let $\epsilon=\min(1/4,r_1/8)$ and choose a power of two $Q$ with $2/Q<r_1/8$ and $1/Q<\epsilon/3$. Take $N\ge8Q$ with $r_2 Q^2/N<\epsilon/3$. On each of $[0,N/8]$ and $[3N/4,7N/8]$ the slopes $B+\tau x$ span an interval of length at least $r_1/8$. Thus in each interval there is an $x$ with $B+\tau x=p/Q$ for some odd $p$. With $j=\fl x$ and $0\le d<Q$,
\[
        |G(j+d)-G(j)-pd/Q|\le\tau(d+d^2/2)\le\tau Q^2<\epsilon/3 .
\]
The translated grid meets the middle third of each of $(1-\epsilon,1)$ and $(0,\epsilon)$. Choose a fractional part above $1-\epsilon$ in the first block and one below $\epsilon$ in the last. The first index is at most $N/8+Q-1$ and the second at least $3N/4-1$. Their separation is at least $N/2$. For a return, after subtracting the common integer in \eqref{quadratic}, the affine difference must be less than $\epsilon$ at the first test and greater than $-\epsilon$ at the last. Yet it decreases by at least $m\tau N/2\ge r_1/2>2\epsilon$, a contradiction.
\end{proof}

\subsection{Varying the length through a resonance}\label{vary}
Consider any sequence of coprime pairs $(q,p)$ with $q\to\infty$ and a signed limit
\[
 \operatorname{sgn}(\beta)\,q^2(qc-p)\longrightarrow \sigma\rho,
 \qquad \rho>0,\quad \sigma\in\{-1,1\}.
\]
Such pairs exist under \eqref{critical} with $\rho=\lambda$. Indeed choose $q$ realizing the lower limit and $p$ nearest to $qc$. Eventually the pairs are coprime, since reduction by a factor $d\ge2$ would give denominators tending to infinity by irrationality and scaled errors at most $(\lambda+o(1))/d^3$. Now extract a constant sign.

Fix $T>0$ and set $L=\fl{Tq^2/\rho}$. Then \eqref{res} holds with $a=\sqrt{\rho/T}$ and $\delta=\sigma\operatorname{sgn}(\beta)T$. In Proposition~\ref{resonance} put
\begin{equation}\label{subst}
 z=\frac{b\sqrt\rho}{T^{3/2}v},\quad w(z)=|\sigma+z|,\quad
 h(v)=Tw(z),\quad \frac{|\kappa(v)|}{h(v)^3}=\frac{z^2}{b\rho w(z)^3}=:\tau(z).
\end{equation}
In particular $\tau(z)$ is independent of $T$. By Proposition~\ref{global} and \eqref{interpolate}, suppressing the fixed parameters $\sigma,\rho$, we obtain
\begin{equation}\label{J}
 \lim_{q\to\infty}\frac{P(L)}{L^{3/2}}
   =\mathcal P(T):=b\sqrt\rho\,T^{-3/2} J(T),\qquad
 J(T)=\int_0^\infty \Psi(Tw(z),\tau(z))\,\frac{\dd z}{z^2}.
\end{equation}
At $w=0$ set the integrand to zero, as $Tw<1$ in a neighborhood for bounded $T$. The limit is taken separately for each $T$. Only the limiting functions will be differentiated.

\begin{proposition}[Jumps at all column thresholds]\label{derjump}
The functions $J$ and $\mathcal P$ have locally Lipschitz first derivatives on $(0,\infty)$. Off the positive integers they have locally Lipschitz third derivatives. At each integer $m\ge1$ the one-sided limits of their second derivatives exist and satisfy
\[
\begin{aligned}
 J''(m+)-J''(m-)&=-\frac{\sigma\phi(m)}{m b\rho},\\
 \mathcal P''(m+)-\mathcal P''(m-)&=-\frac{\sigma\phi(m)}{m^{5/2}\sqrt\rho}.
\end{aligned}
\]
\end{proposition}
\begin{proof}
Fix $T_0>0$ and restrict $T$ to a compact neighborhood in $(0,\infty)$ with upper endpoint $T_+$. As $z\to\infty$, both $N=\fl{Tw(z)}$ and $N+1$ tend uniformly to infinity and their products with $\tau(z)$ equal $T/(b\rho)+o(1)$ uniformly. By Lemma~\ref{psi}(b) the integral over $[Z,\infty)$ equals $1/Z$ for fixed sufficiently large $Z$. Choose $Z>2$ with $T_0w(Z)$ nonintegral. If $\sigma=-1$, discard $|z-1|<\eta$ with $0<\eta<\min(1/2,1/T_+)$. The integrand vanishes there.

Write $\Delta^2 D_j=D_{j+1}-2D_j+D_{j-1}$ for second differences in the integer index. For $0<z\le Z$ on the retained intervals,
\[
 \Psi(Tw,\tau)=\sum_{j=1}^{M} c_j(\tau)(Tw-j)_+,\quad
 c_j=\Delta^2\psi_j,\quad M=\lceil T_+(Z+1)\rceil ,
\]
where $x_+=\max(x,0)$. The initial segment is zero and each change of slope is $c_j$. For $z$ close enough to zero, $\tau(z)\le1/(256M^3)$, so Lemma~\ref{psi}(a) applies simultaneously to all indices needed, through $M+1$. As $\Delta^2 C_j=\phi(j)$, this gives the exact identity
\[
 \frac{c_j(\tau(z))}{z^2}=
 \frac{\phi(j)}{b\rho w(z)^3}
 +\frac{\Delta^2 K_j\,z^2}{(b\rho)^2 w(z)^6}.
\]
Thus on each linear branch, changing variables to $y=w(z)$ gives terms
\[
           I_j(T)=\int_l^r a_j(y)(Ty-j)_+\dd y,\qquad
           a_j(y)=\frac{c_j(\tau(z))}{z^2}.
\]
Each $a_j$ has a Lipschitz first derivative on its closed interval by Lemma~\ref{psi} away from $z=0$ and the identity above at $z=0$. On the branch with endpoint $z=0$, its value at $y=1$ is $\phi(j)/(b\rho)$. When $\sigma=-1$, the other preimage $z=2$ of $y=1$ lies in the interior of a separate branch.

Dominated convergence gives $I_j'(T)=\int_l^r y a_j(y)\ind_{\{Ty>j\}}\dd y$. This derivative is locally Lipschitz since the moving boundary $j/T$ is locally Lipschitz and the integrand is bounded. Away from a crossing of an endpoint, the fundamental theorem of calculus yields
\[
 I_j''(T)=
 \begin{cases}
  j^2 a_j(j/T)/T^3,& l<j/T<r,\\
  0,& j/T\notin[l,r].
 \end{cases}
\]
The right-hand side has locally Lipschitz first derivative on either open region. Near $T_0$ neither the cutoff at $Z$ nor the edges of the discarded neighborhood cause crossings. Only the endpoint $z=0$ can do so, and only for $T_0=j=m$ a positive integer.

If $\sigma=1$, the branch starts at $y=1$ and the node $m/T$ leaves it as $T$ increases through $m$. If $\sigma=-1$, the branch ends at $y=1$ and the node enters it. On the active side sufficiently near $m$, the crossing term in $J''$ is exactly
\[
      \frac{\phi(m)}{m b\rho}
      +\frac{\Delta^2 K_m}{(b\rho)^2m^4}\,T(T-m)^2 .
\]
On the opposite side it is zero. This proves the claimed jump for $J$. Since $J$ and $J'$ are continuous, multiplying by the smooth prefactor in \eqref{J} gives the second jump.
\end{proof}

A common limit for $P(L)/H$ would make $\mathcal P$ constant, contradicting even the jump at $m=1$. Uniform convergence of the profiles implies convergence of the total by evaluation at infinity. Together with Section~\ref{universal}, this proves Theorem~\ref{main}.

\begin{corollary}[Limit curves and the accumulation set]\label{interval}
Assume \eqref{error}--\eqref{curv}. The accumulation set of $P(L)/L^{3/2}$ is a compact interval containing $\sqrt b\,\CC$.

Fix any sequence of coprime pairs as in Section~\ref{vary} with nonzero signed limit $\sigma\rho$. Its curve in \eqref{J} extends continuously to $[0,\infty]$ with
\[
                  \mathcal P(0)=\mathcal P(\infty)=\sqrt b\,\CC .
\]
Its range is a nondegenerate compact interval. Moreover, writing $L_q(T)=\fl{Tq^2/\rho}$, we have
\begin{equation}\label{window}
 \sup_{r_q\le T\le R_q}
 \left|\frac{P(L_q(T))}{L_q(T)^{3/2}}-\mathcal P(T)\right|\longrightarrow0
 \quad\text{if}\quad qr_q\to\infty,\quad R_q/q^2\to0,
\end{equation}
where $0<r_q\le R_q$.

In the critical case \eqref{critical} the accumulation set has a strictly positive lower endpoint and is exactly the union of the extended ranges over all such signed limits with $0<\rho<\infty$. If $\liminf q^2\nn{qc}$ is zero the lower endpoint is zero, and if it is infinite the interval reduces to the universal value.
\end{corollary}
\begin{proof}
Every factor extends to the right, so $P(L+1)\ge P(L)$. By \eqref{sandwich} the normalized count is bounded and can decrease by at most $O(1/L)$ in a single step. For each value strictly between the lower and upper limits there are arbitrarily late downward crossings, whose overshoots therefore tend to zero. This proves the interval assertion. Theorem~\ref{main} gives the universal value along \eqref{conv} and the singleton case. The remaining endpoint assertions for the accumulation set follow from \eqref{order}.

\emph{Moving parameters.}
Along the fixed sequence, take $T_q\to T_*\in[0,\infty]$, with $T_q>0$, $qT_q\to\infty$ and $T_q/q^2\to0$. Write $L=L_q(T_q)$. Then $L/q\to\infty$ and $\sqrt L/q^2\to0$. For $0<T_*<\infty$, \eqref{res} holds with $a=\sqrt{\rho/T_*}$ and $\delta=\sigma\operatorname{sgn}(\beta)T_*$. Propositions~\ref{resonance} and~\ref{global} give $P(L)/L^{3/2}\to\mathcal P(T_*)$ directly.

For either endpoint we verify \eqref{avoid}. Fix $C>0$. If $1\le r\le C\sqrt L$ and $q\nmid r$, coprimality gives
\[
       L\nn{rc}\ge L(1/q-r|c-p/q|)\ge L/(2q)\longrightarrow\infty
\]
eventually, since $|c-p/q|=O(q^{-3})$ and $\sqrt L/q^2\to0$. If $T_*=0$, then $\sqrt L/q\to0$ and there are no positive multiples of $q$ in this range eventually. If $T_*=\infty$, for $r=dq$ we have $d|qc-p|=O_C(\sqrt L/q^3)=o(1)$ uniformly, so $L\nn{rc}\ge L|qc-p|\sim T_q$. Thus Section~\ref{universal} gives the universal limit at both endpoints. These arguments apply unchanged on subsequences.

\emph{Continuity at the endpoints and uniformity.}
For any positive $T_i$ tending to either endpoint, choose denominators $q_i$ successively from the given sequence so that the error in \eqref{J} at the fixed $T_i$ is below $1/i$, $q_iT_i>i$, and $T_i/q_i^2<1/i$. The moving-parameter result proves $\mathcal P(T_i)\to\sqrt b\,\CC$. Together with Proposition~\ref{derjump}, this proves continuity on the compactified interval and nondegeneracy of the range. If \eqref{window} failed, parameters in the stated windows with errors bounded away from zero would have a subsequence converging in $[0,\infty]$. The moving-parameter result and continuity give a contradiction.

\emph{Exhaustion.}
Assume \eqref{critical}. All values listed occur by \eqref{J} and \eqref{conv}. Conversely, take lengths along which the normalized counts converge. If \eqref{avoid} holds, the value is universal. Otherwise pass to a subsequence with reduced $p/q$ satisfying $q\le C\sqrt L$ and $L|qc-p|\le C$ for a fixed $C$. Reduction preserves both upper bounds, and $q\to\infty$ by irrationality. Since
\[
    (q/\sqrt L)^2 L|qc-p|\ge\inf_{j\ge1}j^2\nn{jc}>0,
\]
both factors stay away from zero. Extract limits $a$ and $\delta$ as in \eqref{res}. Then $\rho=a^2|\delta|$, $\sigma=\operatorname{sgn}(\beta\delta)$ and $T=|\delta|$ give \eqref{subst}. Proposition~\ref{global} yields the corresponding value in \eqref{J}.
\end{proof}

\begin{remark}[An explicit critical slope]\label{example}
Let $c=[0;2,a_2,a_3,\ldots]$ with $a_{j+1}=q_j$ for $j\ge1$, where $q_j$ is the denominator of its $j$th convergent. Then $q_{j+1}=q_j^2+q_{j-1}$, so $q_j^2\nn{q_jc}\to1$ by the bounds $1/(q_{j+1}+q_j)<\nn{q_jc}<1/q_{j+1}$. For $q_j\le q<q_{j+1}$ one has $\nn{qc}\ge\nn{q_jc}$. Indeed, express $(q,p)$ for the nearest $p$ in the unimodular basis of consecutive convergent pairs. If both coefficients are nonzero they must have opposite signs by the denominator restriction, so the two signed errors reinforce each other. The case of a zero coefficient is immediate. Thus $\lambda=1$ in \eqref{critical}. Even for $u_n=\fl{cn+\log n}$ the normalized count then has a nondegenerate interval of positive limit points.
\end{remark}

\section{The Fibonacci delay sequence}\label{fib}

Let $F_0=0$, $F_1=1$ and $F_{n+2}=F_{n+1}+F_n$. For $n\ge50$ define
\begin{equation}\label{delay}
 b_t=\left\lfloor\frac{2(t+1)}3\right\rfloor,\quad
 W_t=(2^{b_t}-1)\binom{t}{b_t},\qquad
 \ell_n=\min\{t\ge1: W_t\ge F_{n+1}-1\}.
\end{equation}
This is the maximum finite delay of one-axis substitution coverage in strong Kleene logic and the logic of paradox, with ordinary recalculation and the hypotheses of \cite[Theorem~1.1]{delay}. Here $n$ denotes the size of the negative-clause core. The following count concerns the sequence \eqref{delay} itself.

\begin{corollary}\label{fibtheorem}
For the increments of \eqref{delay}, the total number of distinct factors of length $L$ and the number of such factors occurring only finitely often are both asymptotic to
\[
                        \frac{\CC}{\sqrt{2\log 3}}\,L^{3/2}.
\]
\end{corollary}
\begin{proof}
Set $\ph=(1+\sqrt5)/2$, $\nu=\log\ph$, $\lambda_0=\log3$ and $c=\nu/\lambda_0$. Since $|F_{n+1}-\ph^{n+1}/\sqrt5|<1/2$, integrality gives the exact equivalence
\[
 W_t\ge F_{n+1}-1\quad\Longleftrightarrow\quad
 n<A(t)=\frac{\log(W_t+3/2)+\tfrac12\log5}{\nu}-1 .
\]
By \cite[Lemma~2.1]{sturm}, with $K=3/(2\sqrt\pi)$,
\[
 \log W_t=\lambda_0 t-\tfrac12\log t+\log K-\frac{\gamma_{t\bmod3}}{t}+O(t^{-2}),
 \qquad (\gamma_0,\gamma_1,\gamma_2)=(7,7,19)/24 .
\]
Adding $3/2$ inside the logarithm costs $O(1/W_t)$. Thus \eqref{error} holds with $h_0=3$ and
\[
 f(t)=\frac{\lambda_0 t-\tfrac12\log t+\log K+\tfrac12\log5}{\nu}-1 .
\]
As $f''(t)=1/(2\nu t^2)$ and $x(r)\sim cr$, inverse differentiation gives $\beta=c/(2\nu)=1/(2\lambda_0)$.

Irrationality of $c$ follows by conjugating a putative identity $\ph^v=3^u$ with positive integers $u,v$. For the stronger arithmetic input we use \cite[Lemma~6.1]{sturm}, based on the irrationality exponent theorem for curve periods \cite{periods}. For the checks of the external Lean statement see \cite{checks}. Both logarithms are integrals of $\mathrm dt/t$ on the multiplicative group from $1$ to positive algebraic endpoints. Their quotient is in the indicated field, hence has irrationality exponent two. In particular $\nn{qc}\gg q^{-3/2}$, which suffices for Theorem~\ref{main}. The $L+1$ recurrent words of \cite[Theorem~1.1]{sturm} contribute $o(H)$.
\end{proof}

\subsection{Finite counts}
The following values illustrate the variation of the normalized count at finite lengths. They play no role in the proofs.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$L$ & $P(L)$ & Transient & $P(L)/L^{3/2}$ & First seen by $H$\\
\midrule
512 & 4\,444 & 3\,931 & 0.38359 & 3\,946\\
1\,024 & 12\,769 & 11\,744 & 0.38968 & 11\,751\\
2\,048 & 36\,098 & 34\,049 & 0.38948 & 34\,235\\
4\,096 & 113\,457 & 109\,360 & 0.43280 & 105\,482\\
8\,192 & 328\,961 & 320\,768 & 0.44367 & 279\,897\\
12\,000 & 566\,090 & 554\,089 & 0.43064 & 489\,545\\
\bottomrule
\end{tabular}
\end{center}
The last column counts distinct factors whose first start is at most $H$. To justify the finite cutoff, let $\delta_j=\lceil cj\rceil-cj$. By \cite[Lemma~2.1 and proof of Theorem~1.1]{sturm}, a block of length $j$ beginning at $r\ge1000$ has weight between $\fl{cj}$ and $\lceil cj\rceil$ whenever $r\delta_j>11j/20+40$. These bounds on all subblocks imply that a word is mechanical. Indeed the prefix sums minus $ci$, including the empty prefix, then have range less than one, giving a common intercept.

We enclosed $c$ between consecutive multiples of $10^{-45}$ by the positive series for $2\operatorname{arctanh}((z-1)/(z+1))=\log z$ with a geometric remainder. Using the resulting lower bounds $\delta_j^-$, we obtained
\[
 N=\max\left(1000,\max_{1\le j\le12000}
  \left(1+\left\lfloor\frac{11j/20+40}{\delta_j^-}\right\rfloor\right)\right)=29\,159\,983 .
\]
Beyond this cutoff all words of the lengths in question are mechanical. Through index $N+12\,000$, outward-rounded dyadic recurrences for Fibonacci numbers and binomial coefficients verified at each selected $t$ that
\[
 2^{b_{t-1}}\binom{t-1}{b_{t-1}}<F_{n+1}<W_t .
\]
The left inequality gives $W_{t-1}<F_{n+1}-1$ by integrality. The prefix contains all $12\,001$ mechanical words of length $12\,000$, checked by sweeping the intercept through the cuts $-ic\bmod1$. Hence shorter mechanical words are covered by right extension. A suffix automaton and a separate count by sorting truncated suffixes and comparing adjacent prefixes agreed for every $L$ from $1$ to $12\,000$ on this common input. The table gives no error bound for the limiting constant.

\clearpage
\section{Further questions}
The proof gives a qualitative limit for the Fibonacci sequence. An effective version of this argument would require both quantitative information on the affine lattice distribution and control of the states near discontinuities of the comparison test. A second question is to compute the universal constant with certified error. The bounds in \eqref{est} control the tails of the integral, leaving a compact range of curvatures. An error term in \eqref{window} would quantify how a rational approximation controls a range of lengths. For critical slopes, \eqref{J} identifies an explicit family of limits. Corollary~\ref{interval} describes the entire interval by these integrals and the universal value. Finding the extrema of this family, even for the slope in Remark~\ref{example}, is a further problem.

\end{document}